\documentclass[11pt]{article}
\usepackage[margin=24mm,a4paper]{geometry}
\usepackage{amsmath,amssymb,booktabs,verbatim}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={An explicit quartic field with forty hyperbolic limit cycles (H(4) >= 40)}}
\makeatletter
\def\@oddhead{\normalfont\small QUARTIC VECTOR FIELDS\quad / \quad Research preprint\hfil 13 December 2026\qquad\thepage}
\let\@evenhead\@oddhead
\let\@oddfoot\@empty
\makeatother
\newcommand{\av}[1]{\left\langle #1\right\rangle}

\newcommand{\eps}{\varepsilon}

\title{An explicit quartic field with forty hyperbolic limit cycles ($H(4)\ge 40$)}
\author{Ivan Bešević}
\begin{document}
{\LARGE\bfseries An explicit quartic field with forty\\[3pt] hyperbolic limit cycles ($H(4)\ge 40$)}\par
Ivan Bešević \quad $\cdot$ \quad An explicit witness for $H(4)\ge 40$ \quad $\cdot$ \quad Supplement to [1]
\medskip\hrule\medskip
\textbf{Proposed result.} The single field below has at least twenty attracting and twenty repelling limit cycles. The argument combines the certified cubic moment estimates of [2] with a uniform derivative certificate for ten remote strips. It uses no generic choice of a regular value. It makes no claim that these cycles exhaust the periodic orbits.

\section*{1. An exact choice for every coefficient}
Put $w=(x,y)$, $J(a,b)=(-b,a)$ and $Uw=(\sqrt d\,x,y-px)$, with the positive root. Use the exact decimals on page 6. Define
\begin{align*}
 H_2&=x^2-by^2,& H_3&=ux^3+vx^2y+y^3,\\
 Q_4&=((y-px)(y-kx)-dx^2)^2+g^2x^2(y-px)^2,& H&=H_2+H_3-Q_4,\\
 D_2&=Xx^2+Yxy+Ty^2,& \Psi&=C/2+(Lx+Ny)/3+D_2/4.
\end{align*}
For $z=r(\cos\theta,\sin\theta)$ let $P_5(z)=r^5P(\theta)$ and $B_3(z)=r^3B(\theta)$. The functions $P$ and $B$ use respectively all six and the first four terms of the ordered basis
\[
 (\cos\theta,\sin\theta,\cos3\theta,\sin3\theta,\cos5\theta,\sin5\theta).
\]
The extensions are polynomials by taking the real and imaginary parts of $(z_1+iz_2)^j(z_1^2+z_2^2)^{(m-j)/2}$ for $m=5,3$ and the indicated odd $j\le m$. Set
\[
 \boxed{\delta=10^{-240},\qquad \eta=0,\qquad \eps=10^{-120}.}
\]
With $K_\delta=H+\delta P_5\circ U$ the proposed witness is
\[
 \boxed{\dot w=J\nabla K_\delta(w)+\eps\,w\big(\Psi(w)+\delta B_3(Uw)/4\big).}
\]
Its divergence is $\eps(C+Lx+Ny+D_2+5\delta B_3(Uw)/4)$, with nonzero cubic part. In particular this is a field of degree exactly four over $\mathbb Q(\sqrt d)$. The expanded coefficients are recorded in \texttt{field.tsv} as rational pairs. Rounding them to conventional floating-point numbers can erase the perturbation.

\textbf{Strategy.} Write $\omega=x\,dy-y\,dx$. The flow is tangent to the kernel of $dK_\delta-\eps(\Psi+\delta B_3(Uw)/4)\omega$. On each scale we split a positive multiple of this form as $dE-\eps\alpha$, absorbing the small Hamiltonian correction into $\alpha$ as an exact differential. This keeps the old energy coordinates and their derivative estimates available at the specified parameter values.

\newpage
\section*{2. Quantitative return criterion}
In each collar write $F(s,E)$, $0\le s\le l$, with $F$ periodic in $s$, oriented by $J\nabla E$ and $\det(F_s,F_E)<0$. A multiple traversal is allowed. Assume an initial energy interval $[a_-,a_+]$ with a collar extending at least $10^{-24}$ beyond each end. Write
\[
 F^*\alpha=A\,ds+B\,dE,\qquad K=A_E-B_s=D(F)\det(F_E,F_s),
 \qquad d\alpha=D\,dx\wedge dy.
\]
Use the same notation with subscript zero for a reference form. Set $I_0(E)=\int_0^l A_0(s,E)\,ds$ so that $I'_0=\int_0^l K_0\,ds$. The bounds used on the enlarged collar are
\[
\begin{array}{c|cccccc}
 &l&|F_s|&|F_E|&|\partial_E\log|\det(F_E,F_s)||&|\alpha|&|D|,\ |\nabla D|\\ \hline
 \text{upper bound}&10^6&2&10^8&10^{19}&10^{10}&10^8
\end{array}
\]
and $|\alpha-\alpha_0|,|D-D_0|<10^{-80}$. Thus $|A|\le2\cdot10^{10}$, $|B|\le10^{18}$, $|K|<10^{17}$ and $|K_E|\le2\cdot10^8(10^{16}+10^{27})<10^{36}$.

The scalar equation $E'=\eps A/(1-\eps B)$ advances in increasing $s$ since $1-\eps B>0$ and the chart is negatively oriented. Starting at $u$ in the initial interval, a first-exit estimate gives $|E(s)-u|\le b_*=4\cdot10^{16}\eps<10^{-24}$. With $\Delta=E(l)-u$, integration of the derivative of $\int_u^{E(s)} B(s,v)\,dv$ gives
\[
 \frac{\Delta}{\eps}-\int_u^{u+\Delta}B(0,v)\,dv
 =\int_0^l A(s,u)\,ds+\int_0^l\int_u^{E(s)}K(s,v)\,dv\,ds .
\]
The left side has the sign of $\Delta$. The right side differs from $I_0(u)$ by at most
$10^6(2\cdot10^{-80}+10^{17} b_*)<10^{-73}$. Opposite endpoint signs of magnitude $>10^{-58}$ therefore give a fixed point in the interior.

At a fixed point the positive return derivative $M$ satisfies
\[
 \frac{\log M}{\eps}=\int_0^l\frac{K(s,E(s))}{1-\eps B(s,E(s))}\,ds .
\]
Indeed the derivative with respect to energy of the scalar right side differs from $\eps K/(1-\eps B)$ by the total derivative of $-\log(1-\eps B)$, whose integral vanishes. Hence
\[
 \left|\frac{\log M}{\eps}-I'_0(u)\right|
 \le10^6(2\cdot10^8\,10^{-80}+10^{36}b_*+2\eps\,10^{18}\,10^{17})<10^{-60}.
\]
Thus $|I'_0|>10^{-44}$ on the initial interval implies hyperbolicity with stability determined by its sign. An increasing primitive return cannot have nontrivial periodic points of higher order. For a repeated traversal $M$ is the corresponding power of the primitive multiplier.

\newpage
\section*{3. Thirty intervals on the fixed scale}
Use coordinates $\xi=\lambda w$, with $\lambda=10^{-18}$ for Far and $\lambda=1$ otherwise. Write $H_\lambda=\lambda^2 H_2+\lambda H_3-Q_4$ and $\Psi_\lambda=\lambda^2 C/2+\lambda(L\xi_1+N\xi_2)/3+D_2(\xi)/4$. Multiplying the pulled-back form by $\lambda^4$ gives the split
\[
 E=H_\lambda,\quad \alpha_0=\Psi_\lambda\omega_\xi,\qquad
 \alpha-\alpha_0=\frac{\delta}{4\lambda}B_3(U\xi)\omega_\xi
       -\frac{\delta}{\lambda\eps}\,d(P_5(U\xi)).
\]
Here and below $\omega_\xi=\xi_1\,d\xi_2-\xi_2\,d\xi_1$. The density correction is $5\delta B_3(U\xi)/(4\lambda)$.

\textbf{Input from [2].} Use the 30 rows $(h_*,r_*)$ in \texttt{data/centers.tsv} in scaled energy. The initial interval is $h_*\pm r_*$ and the collar is $h_*\pm2r_*$, where $10^{-24}<r_*<1.1\cdot10^{-19}$. The contour and moment verifiers of [2] certify
\[
 \pm\sigma I_0(h_*\pm r_*)>10^{-58},\qquad
 \sigma I'_0(E)>10^{-39}\quad (|E-h_*|\le r_*).
\]
The sign $\sigma$ is that of the upper original level. This uses the moment bounds of [2] before the return estimate. Julia and Arb independently replay the 30 contour checks and differential systems. The gradient covers in [2] give $|\nabla E|>10^{-6}$ on the selected bands, and $>10^{-4}$ outside coordinate radius 10.

\textbf{Coordinates.} Start from each unit-speed central contour and flow for time $E-h_*$ along $V=\nabla H_\lambda/|\nabla H_\lambda|^2$. The Hessian norm at coordinate radius $a$ is at most $2(12\cdot29a^2+6\cdot6a+4)$. Applying the gradient bounds at $a=10,101$ gives $|V|<10^6$, $\|DV\|<10^{17}$, since inversion of a vector has derivative norm equal to its inverse squared length. The central curves lie within coordinate radius $100+10^{-79}$. The drift is $<1/2$ and $|F_s|\le\exp(2r_*10^{17})<2$. The energy increases at speed one. Flow uniqueness gives an embedded collar up to traversal multiplicity, and the log-Jacobian derivative is $\operatorname{div} V$, of modulus at most $2\cdot10^{17}$. As in [2], each of at most 500 monotone graph arcs has length $\le 5\cdot202$. A generic vertical line crossing the oval meets each arc at most four times by degree, so the traversal count is at most 2000.

\textbf{Correction.} On coordinate radius 101 the reference form has norm $<10^9$ and its density and density gradient are $<10^7$ by the six coefficient bounds. The sums of absolute coefficients of $P_5\circ U$ and $B_3\circ U$ are bounded by $2\cdot3^5$ and $19\cdot3^3$. Indeed the row sums of $U$ are bounded by 1 and 2. Since $\delta/\lambda\le10^{-222}$ even the gradient term is bounded by $10^{-102}\cdot 10\cdot 2\cdot3^5\cdot101^4$. The full form and density corrections are each below $10^{-80}$. Section 2 applies.

\newpage
\section*{4. Ten remote intervals for the very same field}
Put $z=\delta Uw$, $z=r e_\theta$ and $H_i^*=H_i\circ U^{-1}$, with the same star convention for other polynomials. Write $q(\theta)=Q_4^*(e_\theta)$ and $D_\theta=D_2^*(e_\theta)$. Multiplication of the pulled-back form by $\delta^4$ gives
\begin{align*}
 E&=-r^4q+r^5P,\qquad
 \alpha_0=\frac{D_2^*(z)+B_3(z)}{4\sqrt d}\,\omega_z,\\
 \alpha-\alpha_0&=\frac{1}{\sqrt d}\left(\frac{\delta}{3}(L,N)\cdot U^{-1}z+
 \frac{\delta^2 C}{2}\right)\omega_z-
 \frac{1}{\eps}\,d(\delta H_3^*+\delta^2 H_2^*).
\end{align*}
The determinant factor follows from $\omega_w=\omega_z/(\delta^2\sqrt d)$. The reference density is $(D_2^*+5B_3/4)/\sqrt d$ and the correction is $(\delta(L,N)\cdot U^{-1}z+\delta^2 C)/\sqrt d$. On the unit box use $1/\sqrt d<5$, row sums of $U^{-1}$ below 6 and the coefficient bound $19\cdot2^3$ for $B_3$. Thus $|\alpha|<10^{10}$, $|D|,|\nabla D|<10^8$ and both corrections are $<10^{-80}$, including the terms with $\delta/\eps=10^{-120}$.

\textbf{Coordinates.} Let $h$ be the final decimal on page 6. Write $t=\sqrt{hX_*}$ and $E=-t^4$. For each $j=1,\ldots,10$ use $|X_*-j|\le .01$ initially and $.02$ for the enlarged strip. The energy buffer exceeds $.01h^2>10^{-12}$. With $r=tR$, the next section proves the unique small branch $R^4(q-tPR)=1$, $0<R<1.4$. In fact $R>.8$ since $q<1.5$, $|P|<1.5$ and $r<.042$. Thus $.005<r<.042$. We have
\[
 -E_r=r^3(4q-5rP)>r^3,\quad |E_{rr}|\le20r^2,\quad |E_\theta|\le 2r^4,
\]
using $|q'|\le4\cdot.259$ and $|P'|\le5\cdot1.5$. Parametrize by $s=-\theta$ in increasing flow direction. Then $l=2\pi$, $|F_E|<10^7$, $|F_s|\le3r<1$, and the absolute Jacobian $r/|E_r|$ has log derivative bounded by $(21/r)10^7<10^{11}$. These radial graphs are embedded.

\textbf{Oriented flux.} Denote angular mean by brackets and put
\[
 G(X_*)=\tfrac14\av{R^4(D_\theta+tRB)},\qquad
 I_0(E)=-\frac{2\pi}{\sqrt d}\,h^2X_*^2G(X_*).
\]
The minus sign records clockwise traversal. Differentiating with $E=-h^2 X_*^2$ yields
\[
 I'_0(E)=\frac{2\pi}{\sqrt d}\left(G+\frac{X_*}{2}G'\right).
\]
Section 5 proves opposite endpoint signs with $|G|>10^{-46}$, and $(-1)^j(G+X_*G'/2)>10^{-44}$ on the entire initial strip. Since $h^2X_*^2>10^{-9}$, these bounds imply the hypotheses of Section 2.

\newpage
\section*{5. An interval proof for the remote derivative}
Let $a=(p-k)/\sqrt d$, $b_0=(a^2+g^2/d-4)/8$. Expansion gives $q=1+b_0(1-\cos4\theta)-(a/2)\sin4\theta$ with $|b_0|<.216$, $|a/2|<.043$. On $|\operatorname{Im}\theta|\le.05$, harmonics of order $m$ have modulus at most $\cosh(m/20)$. Bounds $1.02,1.03,1.04$ for $m=3,4,5$ and the coefficient checks in Section 3 of [1] give
\[
 \operatorname{Re}q>.51,\qquad |P|<1.5,\qquad |B|<19,\qquad |D_\theta|<3 .
\]
For complex $|t|\le.1$, $|R|\le1.4$, we have $\operatorname{Re}(q-tPR)>.30$. The principal inverse fourth root maps this disk strictly into itself with derivative modulus $\le.15/(4\cdot.30^{5/4})<.2$. Iteration gives a holomorphic periodic solution, positive for real arguments. The mean integrand has modulus below 6. Both the mean and the $4096$-node trapezoidal average $G_N$ are even in $t$ by antipodal symmetry, hence analytic for $|X_*|\le160$ since $160h<.01$. Shifting the Fourier contours by $.05$ gives
\[
 |G-G_N|\le 12/(e^{4096/20}-1)<10^{-83}.
\]
For the Taylor polynomial $T_{52}$ of $G_N$ in $X_*$, Cauchy's bound on $|X_*|\le11$ gives
\[
 |G-T_{52}|\le10^{-83}+6(11/160)^{53}/(1-11/160)<10^{-59}.
\]
Circles of radius $1/2$ about the initial intervals bound the derivative error by $2\cdot10^{-59}$.

\textbf{Computing the polynomial.} Write $v=tPR/q$, so $v=tPq^{-5/4}(1-v)^{-1/4}$. Apply Lagrange inversion to $(1-v)^{-1}$ and $(1-v)^{-5/4}$ for the two terms in the integrand. The constant term is the node average of $D_\theta/(4q)$. For $m\ge1$ the coefficient of $X_*^m$ is the node average of
\[
 \frac{(1+m/2)_{2m}}{(4+2m)(2m)!}
 \left(\frac{h}{q^{5/2}}\right)^m
 P^{2m-1}\left(PD_\theta/q+B\right),
\]
where the subscript denotes a rising factorial. The dyadic calculation uses $X_*/16$ for conditioning, with outward rounding and half-angle rotations. For each center $j$, expand $T_{52}(j+y)=\sum c_i y^i$. On $|y|\le.01$ subtract $\sum_{i\ge2}i|c_i|(.01)^{i-1}$ from $(-1)^jc_1$, then subtract the derivative error. Call this positive lower bound $m_j$. With $V_j=\sum |c_i|(.01)^i+10^{-59}$, the tests in Section 7 give
\[
 (j-.01)m_j/2-V_j>10^{-44},\quad
 \pm(-1)^jG(j\pm .01)>10^{-46}.
\]
A second 4096-bit check at the 20 endpoints evaluates the radius by bracketing and the derivative combination as the average of $(D_\theta+5tRB/4)/(4q-5tRP)$. On the real parameter range the same angular strip bounds its modulus by 4, so the $10^{-80}$ allowance suffices.

\newpage
\section*{6. Separation, stability and exact inputs}
The 435 fixed-scale pairs have disjoint enlarged energy intervals after dividing the scaled heights by $\lambda^4$. The 45 remote pairs are separated by their own energy. No energy comparison between the two scales is needed. Every fixed-scale orbit has $|w|_\infty\le101\cdot10^{18}$, hence $|\delta Uw|<10^{-219}$. Every remote orbit has $|\delta Uw|>.005$. This separates all 300 remaining pairs. The orbit stays in its enlarged strip by Section 2.

The fixed strips give fifteen attracting and fifteen repelling cycles. Odd remote indices attract and even indices repel. For every selected cycle the primitive transverse multiplier $\mu$ satisfies
\[
 \mu>0,\qquad |\log\mu|>\eps(10^{-44}-10^{-60})/2000>10^{-168}.
\]
Thus the argument gives forty distinct hyperbolic cycles for one fully specified field. The lower bound is conservative and does not estimate a typical multiplier.

\textbf{Exact decimals.} The first block is $p,k,g,d,u,v,b,L,N,X,Y,T,C$. The second is the six coefficients of $P$, the four of $B$ and $h$, in that order.
\begingroup\fontsize{8}{10}\selectfont
\begin{verbatim}
0.978625783705493207392082278889364167005620360699735637722321388233049172164225041508396463
0.998825240137855848132396714066434479424759597585634358621988522960675639978959157036164506
0.364576261469002636488212912248616920161411616454163106578860248294766382355752372127373474
0.058040733870192370225268250746303386923925510555748142039595974445244576447061172823932568
1.953672361761468613491408379507924610688277485220415592649748980934712486613545716277416516
-2.929915459117793870709488478540791087418250159919203982295098518647586392510249034430781515
0.058015090731390932203680374269738639794277471066928901196162512978670864185978999548758098
0.077507645681760562272300493855964568857193850211883623036984247085218232897221967580750056
0.009314126576344932549864465344425819885805969361848667464922109315668035362025440998692155
0.778601643632508595563286024279720000000199999999999999999999999999999999999999999999999999
-0.564696402693493222338032244404477862764953256966128337128464812863041452456426752268724168
-0.222471445948444265446625350914838154952697800165847400193124116014934401438235119517124576
0.000000000000000000000000000000000331087416795415573111043273018952856205257714681162370801
\end{verbatim}
\medskip
\begin{verbatim}
0.23240330103385841586257552561764326764178104844004634563629591841308
-0.29560136821504623774727467976310453989729856303608123582968073940589
0.31078386084897819467704847278506026690725156883045855469901829744681
-0.1435913627291358299164515114084291071796839666052047692011545134814
0.21367504104185119343561957610263585620807959100730206239614380667532
-0.15273812734491024
0.16435241307644806692036198095798915155006314459565017008256338056078
-3.5626667044354414772465419149907585214555601512388502777868440219187
-8.6920586172537609044214552656595488946494790171060693646473908914771
-5.3184376241627225308779830264262921729648809028718181266360234161874
0.000059910973178533253022865375142382325816015319606866766379685119854157
\end{verbatim}
\endgroup

\textbf{Scope.} This preprint proposes a computer-assisted proof. The accompanying repository contains the finite checks. The analytic argument and implementations require independent review. There is no end-to-end formalization of this theorem. ChatGPT assisted with the derivation, implementation and writing.

\small
[1] I. Bešević, \emph{Ten remote cycles for a quartic perturbation of a cubic seed}, 2026.\\
\href{https://doi.org/10.5281/zenodo.25147324}{Zenodo 10.5281/zenodo.25147324}. This supplement fixes the three parameters.

[2] I. Bešević, \emph{Thirty hyperbolic limit cycles in a planar cubic family}, \href{https://github.com/ivan-fr/hilbert16-cubic-30/tree/a63e2633418c02035706d9a0f8ac935db63f2857}{proof and certificate, revision a63e263}, 2026. This cubic seed builds on A. Gerko's \href{https://hexagonmath.org/2612.01066v1}{cubic construction}.

\newpage
\normalsize
\section*{7. Reproducing the certificate}
The \href{https://github.com/ivan-fr/hilbert16-quartic-40}{verification repository} contains the exact input, the expanded field, independent programs and instructions for running them. The file \texttt{data/witness.tsv} records the parameters in decimal scientific notation. In order they are
\begin{center}
\texttt{delta = 1e-240}\qquad \texttt{eta = 0}\qquad \texttt{epsilon = 1e-120}.
\end{center}
The last entry $d$ is the fourth decimal on page 6. In \texttt{data/field.tsv}, a row $(c,i,j,a,b)$ adds $(a+b\sqrt d)x^iy^j$ to component $c$. Both components have fourteen nonzero terms. The arithmetic uses exact rational pairs.

\textbf{Polynomial checks.} Python checks the pullback of $\dot y\,dx-\dot x\,dy$ in the quotient ring with $s^2=d$ for all three coordinate maps of Sections 3 and 4. Julia differentiates the Hamiltonian by an exact six-point stencil on degree-five polynomials and compares both components and the divergence on a $5\times5$ grid. Interpolation gives equality.

For a homogeneous component $(f,g)$ of degree $m=1,\ldots,4$, Lean checks the values of $xg-yf$ and $f_x+g_y$ at $x=1$ and $y=0,\ldots,5$. Euler's formula gives $(m+1)$ times the degree-$(m+1)$ Hamiltonian term for the first expression. Six evaluations determine each homogeneous polynomial by interpolation. If the differences satisfy $xg-yf=0$, they have the form $(xR,yR)$. Zero divergence then gives $(m+1)R=0$. These last deductions explain the finite test.

\textbf{Remote integration.} The columns of \texttt{data/taylor.tsv} give $m$ and the endpoints $a_m,a_m+1$ enclosing $10^{72}$ times the coefficient of $(X_*/16)^m$ of the discrete mean. Python uses 512-bit Arb balls, Julia a $2^{-768}$ dyadic grid. Both check Section 5 with their own arithmetic. A separate direct 4096-bit Arb evaluation tests the endpoints. Lean uses the lower endpoint polynomial. Its extra error on $|X_*|\le11$ is less than $4\cdot10^{-72}$ by geometric summation. The Lean calculation allows $10^{-58}$ for the value and twice that for the derivative, including the analytic tail. It translates to $X_*=j+z/100$ and clears denominators with $10^{72}1600^{52}$.

\textbf{Counting.} Lean, Python and Julia check the enlarged intervals, the signs used for stability and every pair in \texttt{data/strip-pairs.tsv}. The fixed heights in \texttt{data/strips.tsv} use the original energy $H$. The remote heights use $E$ from Section 4.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Scale & Attracting & Repelling & Pairs within scale\\
\midrule
Fixed & 15 & 15 & 435\\
Remote & 5 & 5 & 45\\
\bottomrule
\end{tabular}
\end{center}
The Lean proofs check finite statements from the supplied data. The contour and quadrature calculations, the analytic estimates and the return argument remain separate parts of the proof.
\end{document}